\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathrsfs,amsmath,amssymb,amsthm,mathtools,esint}
\usepackage[letterpaper,textwidth=15.65cm,textheight=24.6cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,array,booktabs,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Dimension-free weak and Lorentz inverses for the nonlinear Riesz transform},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},pdfsubject={Mathematics},pdfkeywords={Riesz transform, weak spaces, Lorentz spaces, nonlinear coercivity, power commutator}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi

\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}

\title[Dimension-free weak and Lorentz inverses for the nonlinear Riesz transform]{Dimension-free weak and Lorentz inverses for the nonlinear Riesz transform}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.78\linespacing\@plus.25\linespacing\@minus.12\linespacing}%
  {.28\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\makeatother

\date{}
\begin{document}
\begin{abstract}
For every $1<p<\infty$, the weak $L^p$ norm to power $p-1$ is controlled by the weak $L^{p'}$ norm of the nonlinear Riesz composite $R^*(|Rf|^{p-2}Rf)$, with a constant independent of dimension. We obtain corresponding two-sided Lorentz bounds for all secondary indices at and near the natural exponent, a coercive-flux extension, and a linear-in-parameter Lorentz estimate for the power perturbation of a field annihilated by a linear operator.
\end{abstract}
\maketitle

\section{Introduction}
The Riesz transforms connect first derivatives of functions to scalar Fourier multipliers, and nonlinear compositions with these transforms provide a scalar representation of nonlinear divergence-form operators. For example, for a smooth rapidly decreasing potential \(u\), taking \(f=(-\Delta)^{1/2}u\) identifies the vector Riesz transform of \(f\), up to the convention for its sign, with \(\nabla u\). Composing the power map \(z\mapsto |z|^{p-2}z\) with the adjoint transform is therefore closely related to the \(p\)-Laplace energy. In the study of conformally invariant elliptic systems, estimates of this type arise in controlling the gradient through its nonlinear flux. Schikorra and Strzelecki \cite{SS} explain this connection in their discussion of higher-dimensional \(H\)-systems and \(n\)-harmonic maps.

At the energy exponent, ordinary Lebesgue-space coercivity follows from the pairing of the flux with the gradient and the boundedness of the vector Riesz transform. In a weak Lebesgue space, boundedness of the weak norm does not imply global integrability of that energy pairing. Consequently the same duality argument cannot be applied globally without additional assumptions. The power-perturbation techniques associated with nonlinear interpolation (see Iwaniec \cite{Iwa}) offer a different way to control solutions near the energy exponent. The issue here is the borderline weak estimate and its relation to the scale of Lorentz spaces, including the limiting secondary index.

Schikorra and Strzelecki \cite[Problem~3.2]{SS} ask whether a weak-space reverse estimate for the nonlinear Riesz composite holds at the natural exponent. They note the elementary Hilbert case $p=2$ and the strong Lebesgue estimate, and describe the known stability theorem at nearby noncentral exponents via nonlinear commutators. Iwaniec's nonlinear interpolation theorem \cite[Theorem~5.2]{Iwa} derives interior strong bounds from weak endpoint assumptions on nonlinear solution operators. The central Lorentz line calls for a different estimate. Our argument instead uses only adjacent strong bounds on the underlying linear operators, deriving an exponentially localized inequality for the energy at each amplitude level. Martino and Schikorra \cite[discussion after Theorem~2.5]{MS} also ask for Lorentz stability with controlled dependence on the exponent perturbation. The two results developed here address complementary aspects of this issue. First, the localized amplitude estimates recover a weak inverse at the natural exponent even when the total energy sum is infinite, and yield the neighboring Lorentz comparison, with no dependence of the constants on the ambient dimension. Second, an amplitude-dependent subtraction using the cancellation of a linear operator gives the power-perturbation bound with a factor linear in the perturbation exponent. The latter applies in particular to the whole-space curl components of gradients.

Use $R=(R_1,\ldots,R_n)$ with multipliers $-i\xi_j/|\xi|$ on $\mathbb R^n$, $R^*v=-\sum_j R_jv_j$, and $J_p(z)=|z|^{p-2}z$ with $J_p(0)=0$. Vector norms are Euclidean. For $1<a<\infty$ and $0<q\le\infty$ use
\[
 \|g\|_{a,q}=\|t^{1/a}g^*(t)\|_{L^q(dt/t)},
\]
where $g^*$ is the decreasing rearrangement of its absolute value (or length). All linear operators on weak spaces are their compatible extensions to the sum of adjacent strong spaces, as specified below.
\begin{theorem}\label{thm:main}
For all $n\ge1$, $1<p<\infty$ and $f\in L^{p,\infty}(\mathbb R^n)$,
\[
 \|f\|_{p,\infty}^{p-1}\le C_p\|R^*J_p(Rf)\|_{p',\infty},\qquad
 p'=p/(p-1),\]
where $C_p$ is independent of dimension. There exists $\delta_p>0$ such that for $|r-p|<\delta_p$, every $0<q\le\infty$, and every $f\in L^{r,\infty}$,
\[
 \|f\|_{r,q}^{p-1}\asymp_{p,r,q}
 \|R^*J_p(Rf)\|_{r/(p-1),q/(p-1)} .
\]
The equivalence holds in extended quasi-norms, with \(\infty/(p-1)=\infty\), and dimension-independent constants. The central weak estimate also holds if $f$ is only assumed in $L^{p-\zeta}+L^{p+\zeta}$ for a sufficiently small fixed $\zeta>0$ and the output is known in $L^{p',\infty}$.
\end{theorem}
For the reverse estimate, the field $J_p(Rf)$ can be replaced by any measurable $v$ satisfying $\operatorname{Re}\langle Rf,v\rangle\ge c|Rf|^p$ and $|v|\le C|Rf|^{p-1}$ pointwise. Constants and the neighborhood of $p$ then depend also on $c,C$. Section~\ref{sec:linear} establishes the Lorentz and layer bounds for the linear operators. Sections~\ref{sec:energy}--\ref{sec:near} derive an exponentially localized coercive energy inequality and use it to prove Theorem~\ref{thm:main}. Section~\ref{sec:power} proves the Lorentz power estimate.

\section{Linear bounds, rearrangements, and amplitude levels}\label{sec:linear}
For each $1<u<\infty$,
\begin{equation}\label{eq:strong}
 \|R\|_{L^u\to L^u(\ell^2)}+\|R^*\|_{L^u(\ell^2)\to L^u}\le C_u,\qquad
 R^*R=\mathrm{Id}.
\end{equation}
These are the classical dimension-free vector Riesz estimates (see, for example, \cite[Introduction]{KWZ}). For the method-of-rotations proof, let \(H_\vartheta\) be the one-dimensional Hilbert transform in direction \(\vartheta\in S^{n-1}\) and \(d\sigma\) normalized surface measure. By comparing multipliers, $Rf=c_n^{-1}\int \vartheta H_\vartheta f\,d\sigma$, with $c_n=\int|\vartheta_1|d\sigma$. Pair this identity with a vector test $g$. H\"older in the product $(x,\vartheta)$ bounds the pairing before division by $c_n$ by
\[
 \left(\iint|H_\vartheta f(x)|^u\,dx\,d\sigma\right)^{1/u}
 \left(\iint|\vartheta\cdot g(x)|^{u'}\,dx\,d\sigma\right)^{1/u'}.
\]
The first factor is at most $C_u\|f\|_u$ by slicing parallel lines and the one-dimensional Hilbert bound. The second is at most $C_{u'}n^{-1/2}\|g\|_{u'}$ by rotation invariance and the sphere-coordinate moment formula
\[
 \int|\vartheta_1|^v d\sigma
 =\frac{\Gamma(n/2)\Gamma((v+1)/2)}{\sqrt\pi\Gamma((n+v)/2)}
 \asymp_v n^{-v/2}\]
for fixed $v>0$ and $n\ge1$. The same formula gives $c_n\asymp n^{-1/2}$. For complex vectors split into real and imaginary parts, changing constants by at most a fixed factor. Duality gives the adjoint bound. The left-inverse identity is immediate from the multipliers on $L^2$ and extends to other strong spaces by density.

The strong bounds imply the following Lorentz estimates. Let $U$ be any compatible linear operator bounded on $L^{a_-}$ and $L^{a_+}$, including possibly vector-valued spaces, where $a_-=a-d$, $a_+=a+d$, $1<a_-<a<a_+<\infty$. For $g$ of finite weak $L^a$ norm, split in decreasing rearrangement order at measure $2^j$ (fractional cuts of level sets may be used on the nonatomic underlying space). The large part is in $L^{a_-}$, the small part in $L^{a_+}$, by integrating the weak-rearrangement bound. Thus $U$ acts through its consistent extension to the sum. Chebyshev for the two output parts and the rearrangement triangle inequality yield, for $b_k=2^{k/a}g^*(2^k)$,
\begin{equation}\label{eq:rearr}
 2^{j/a}(Ug)^*(2^{j+1})
 \le C\sum_{\pm}\|U\|_{a_\pm\to a_\pm}
   \left(\sum_{k\in\mathbb Z}2^{-d|k-j|/a}b_k^{a_\pm}\right)^{1/a_\pm}.
\end{equation}
For the large part, bound $\int_0^{2^j}g^*(t)^{a_-}dt$ by its dyadic sum; the factors after multiplying by $2^{j(1/a-1/a_-)}$ and raising to $a_-$ become $2^{(k-j)(1-a_-/a)}$ for $k<j$. For the small part the same factors with $a_+$ and $k\ge j$ are $2^{(k-j)(1-a_+/a)}$. Both are the indicated geometric weights on their respective half axes. Extending the sums to all $k$ gives \eqref{eq:rearr}. The Lorentz quasi-norm is comparable to the $\ell^q$ norm of the dyadic rearrangement sequence by monotonicity. For $q/a_\pm\ge1$, geometric convolution is bounded by the usual sequence Young inequality; for $0<q/a_\pm<1$, apply subadditivity of the corresponding power and sum the powers of the kernel; for $q=\infty$, use the supremum and kernel sum. Hence $U$ is bounded on all $L^{a,q}$, including all positive secondary indices. For nonsymmetric endpoints around $a$ the same proof uses the smaller of the two positive distances in the exponent. In particular all Riesz and adjoint Lorentz bounds below are dimension-free by \eqref{eq:strong}, and $R^*R=\mathrm{Id}$ remains valid on the sum space since the identity holds on each summand and the extensions agree on intersections. 

We also record the amplitude-layer expression for the norms. If $d_i=\int_{\{2^i\le|g|<2^{i+1}\}}|g|^p$, then for $r>0$ and $0<q\le\infty$,
\begin{equation}\label{eq:layernorm}
 \|g\|_{r,q}^{r}\asymp_{p,r,q}
      \big\|(2^{(r-p)i}d_i)_i\big\|_{\ell^{q/r}},
\end{equation}
where the right is the supremum if $q=\infty$. For the distribution $\lambda_g(u)=|\{|g|>u\}|$, the rearrangement formula by layer cake gives $\|g\|_{r,q}^q=r\int_0^\infty u^{q-1}\lambda_g(u)^{q/r}du$ for finite $q$, and the corresponding supremum for $q=\infty$. Discretize with base $2$ by monotonicity. Using thresholds with weak inequality rather than strict changes only a shift in the sum. Then $2^{ri}\lambda_g(2^i)$ is comparable, up to such shifts, to $\sum_{l\ge i}2^{-r(l-i)}2^{(r-p)l}d_l$. Its own $l=i$ summand gives the lower comparison; the upper follows by convolution with a geometric kernel for every positive exponent as above. The same argument works for any fixed base exceeding one. This proves \eqref{eq:layernorm}.

\section{Coercive energy by amplitude level}\label{sec:energy}
\begin{proof}[Proof of the central weak estimate in Theorem~\ref{thm:main}]
Write $w=Rf$, $v=J_p(w)$ and $h=R^*v$. In this section assume first $f\in L^{p,\infty}$. By the linear bounds, $w$ is weak $L^p$ and $h$ is weak $L^{p'}$, the latter because $|v|=|w|^{p-1}$. Split independent amplitude levels
\[
 E_i=\{2^i\le|w|<2^{i+1}\},\qquad
 F_j=\{2^{(p-1)j}\le|h|<2^{(p-1)(j+1)}\},\]
and let
\[
 A_i=\int_{E_i}|w|^p,\qquad D_j=\int_{F_j}|h|^{p'}.
\]
Both sequences are bounded by \eqref{eq:layernorm}. Write $w_i=1_{E_i}w$, $v_j=1_{E_j}v$, $h_j=1_{F_j}h$. Let $u_-=p-d$, $u_+=p+d$ for fixed sufficiently small $d>0$ and put
$\gamma=\min(1-p/u_+,p/u_--1)>0$.
Consider real parts of the pairings
\[
 M_{ij}=\operatorname{Re}\langle RR^*w_i,v_j\rangle,\qquad
 N_{ij}=\operatorname{Re}\langle R^*w_i,h_j\rangle .
\]
For $i\le j$ use $u=u_+$, and otherwise use $u=u_-$. Since a single amplitude layer has
$\|w_i\|_u\le C2^{i(1-p/u)} A_i^{1/u}$, while
\[
 \|v_j\|_{u'}\le C2^{j((p-1)-p/u')}A_j^{1/u'},\qquad
 \|h_j\|_{u'}\le C2^{j((p-1)-p/u')}D_j^{1/u'},
\]
H\"older and \eqref{eq:strong} imply
\begin{align}
 |M_{ij}|&\le C_0 2^{-\gamma|i-j|} A_i^{1/u}A_j^{1/u'},\notag\\
 |N_{ij}|&\le C_0 2^{-\gamma|i-j|} A_i^{1/u}D_j^{1/u'}.\label{eq:pair}
\end{align}
Here the power $(p-1)-p/u'=p/u-1$ is the negative of the input exponent. These bounds apply to both \(u=u_\pm\): on \(E_i,F_j\) the amplitude lies within a fixed factor of the specified level, with constants depending only on \(p,u_\pm\).

Two identities express the cancellation:
\begin{equation}\label{eq:row}
 \sum_i M_{ij}=A_j,\qquad \sum_j M_{ij}=\sum_j N_{ij}.
\end{equation}
The first uses $RR^*w=w$ from $w=Rf$ and the left inverse, and $\operatorname{Re}\langle w,v_j\rangle=A_j$. The second uses $R^*v=h$. To justify these for weak input, each fixed layer is in both strong endpoints (it has bounded amplitude and finite measure); the sum of $w_i$ over large positive $i$ converges in $L^{u_-}$ and the negative tail in $L^{u_+}$, since the $A_i$ are bounded and the factors $2^{i(u_\pm-p)}$ are summable in the corresponding directions. For $v_j,h_j$ the positive tail uses $L^{u_+'}$ and the negative tail $L^{u_-'}$ by the same power computation. Thus pairing a finite layer with the sum space limit and the adjoint identities passes to the limit correctly. The absolute sums for fixed row or column also follow directly from \eqref{eq:pair}.

Fix a central level $k\in\mathbb Z$ and choose $0<\eta<\gamma/2$. Put $\rho_i=2^{-\eta|i-k|}$. The double sums weighted on either index are absolutely convergent by \eqref{eq:pair}, since the unweighted layer masses are bounded and the exponential kernel is summable. We may therefore use \eqref{eq:row} in the following exact weighted identity:
\begin{equation}\label{eq:weighted}
 \sum_j\rho_j A_j
 =\sum_{i,j}(\rho_j-\rho_i)M_{ij}+\sum_{i,j}\rho_i N_{ij}.
\end{equation}
The first term is a small change-of-weight error. For every pair $i,j$,
\[
 |\rho_i-\rho_j|\le \rho_i(2^{\eta|i-j|}-1),\qquad
 |\rho_i-\rho_j|\le \rho_j(2^{\eta|i-j|}-1),
\]
since the ratios of either weight to the other are at most $2^{\eta|i-j|}$. In \eqref{eq:pair} use $A_i^{1/u}A_j^{1/u'}\le A_i+A_j$ and on each resulting term retain its own index weight. The first double sum in absolute value is thus bounded by
\[
 2C_0\sum_{l\in\mathbb Z}2^{-\gamma|l|}(2^{\eta|l|}-1)
       \sum_i\rho_i A_i .
\]
The coefficient tends to zero with $\eta\downarrow0$ by dominated convergence under $\eta<\gamma/2$. Choose $\eta>0$ once, depending only on $p$, making it at most $1/4$.

For the second term in \eqref{eq:weighted}, Young's inequality with an adjustable coefficient gives for both selected $u$
\[
 A_i^{1/u}D_j^{1/u'}\le \tau A_i+C_{u,\tau}D_j
\]
with $\tau>0$ arbitrarily small. Sum the exponential factor from \eqref{eq:pair}. Choose $\tau$ so the $A_i$ contribution is at most $\frac14\sum_i\rho_i A_i$. For the $D_j$ term use $\rho_i\le2^{\eta|i-j|}\rho_j$, leaving a summable kernel $2^{-(\gamma-\eta)|i-j|}$. Absorbing the two quarters proves
\[
 \sum_i\rho_i A_i\le C_p\sum_j\rho_j D_j.
\]
As $\rho_k=1$, this yields the pointwise-in-level estimate
\begin{equation}\label{eq:local}
 A_k\le C_p\sum_j2^{-\eta|j-k|}D_j\qquad(k\in\mathbb Z).
\end{equation}
 If $v$ is a general coercive flux as in the introduction, the same layer pairing estimate holds with its growth constant, and the column identity becomes $\sum_i M_{ij}\ge c A_j$. Replacing the absorption threshold \(1/4\) by \(c/4\) and choosing correspondingly smaller \(\eta,\tau\) depending only on \(p,c,C\) yields \eqref{eq:local} for the coercive flux.

Take the supremum over $k$ in \eqref{eq:local}. Formula \eqref{eq:layernorm} with $r=p,q=\infty$, and its version at base $2^{p-1}$ for $h$ with power $p'$, yield
\[
 \|w\|_{p,\infty}^p\le C\|h\|_{p',\infty}^{p'}.
\]
Taking the $1/p'$ power and using $f=R^*w$ with the weak Riesz bound gives the first assertion of Theorem~\ref{thm:main}.
\end{proof}

\section{Neighboring Lorentz exponents and the enlarged domain}\label{sec:near}
\begin{proof}[Proof of the remaining assertions of Theorem~\ref{thm:main}]
Let now $|r-p|$ be small and $f\in L^{r,\infty}$. The linear bounds give $w\in L^{r,\infty}$ and $h\in L^{r/(p-1),\infty}$ for the ordinary or coercive flux, so the amplitude energies satisfy
\[
 A_i+D_i\le C_f 2^{(p-r)i}.
\]
Shrink $|r-p|$ so it is less than $\eta/2$, also ensuring $r$ lies strictly between $u_-,u_+$ and $r/(p-1)$ between $u_+',u_-'$. Then the expansions underlying \eqref{eq:row} still converge on the respective strong endpoints: on a positive or negative tail the power becomes a multiple of $2^{i(u_\pm-r)}$ for $w$, and of $2^{i((p-1)u_\pm'-r)}$ for $v,h$, with the required signs. Using Young's inequality in \eqref{eq:pair}, the weighted double sums are bounded by geometric shifted sums of $\rho_i A_i$ and $\rho_iD_i$ (or the corresponding index-$j$ sums); all are absolutely convergent since $|p-r|<\eta$. Therefore \eqref{eq:local} holds unchanged. Multiply by $2^{(r-p)k}$:
\[
 2^{(r-p)k}A_k\le C_p\sum_j
        2^{-(\eta-|r-p|)|j-k|}\,2^{(r-p)j}D_j .
\]
Take the $\ell^{q/r}$ quasi-norm, using geometric convolution as in Section~2. Formula \eqref{eq:layernorm} for $w$ gives $\|w\|_{r,q}^{r}$ on the left. For $h$ the level base is $2^{p-1}$, the norm exponent is $r/(p-1)$ and the power in $D_j$ is $p'$. The corresponding renormalization is
$2^{(p-1)(r/(p-1)-p')j}=2^{(r-p)j}$ and its sequence exponent is $(q/(p-1))/(r/(p-1))=q/r$. Thus
\[
 \|w\|_{r,q}^{r}\le C\|h\|_{r/(p-1),q/(p-1)}^{r/(p-1)}.
\]
Take power $(p-1)/r$ and use $f=R^*w$ to prove the reverse bound. For the ordinary composite the forward bound follows from the exact rearrangement identity $(|w|^{p-1})^*(t)=(w^*(t))^{p-1}$ and the two linear bounds. For a coercive flux, the pointwise growth condition \( |v|\le C|Rf|^{p-1}\) likewise gives the forward bound. All implied constants are dimension-independent.

For the larger domain at the central exponent, suppose $f\in L^{p-\zeta}+L^{p+\zeta}$ with $\zeta>0$ so small that these exponents and their divided powers lie inside the surrounding endpoints used above, and $h\in L^{p',\infty}$. The vector transform sends $f$ to the corresponding sum. Chebyshev on its two summands gives on a level $i$ the bound
\[
 A_i\le C_f(2^{\zeta i}+2^{-\zeta i})\le 2C_f2^{\zeta|i|}.
\]
Write \(w=w_1+w_2\), \(w_1\in L^{p-\zeta}\), \(w_2\in L^{p+\zeta}\). Split \(v=v\mathbf1_{\{|w_1|\ge |w_2|\}}+v\mathbf1_{\{|w_2|>|w_1|\}}\). On the two sets the growth bound gives \(|v|\le C2^{p-1}|w_1|^{p-1}\) and \(|v|\le C2^{p-1}|w_2|^{p-1}\), respectively; hence \(v\in L^{(p-\zeta)/(p-1)}+L^{(p+\zeta)/(p-1)}\), and \(R^*v\) is well defined. The strict larger strong-endpoint gaps used for the pairing series ensure summability of its level tails; specifically choose \(\zeta<\min(p-u_-,u_+-p,p-(p-1)u_+', (p-1)u_-'-p)\). The $D_i$ are bounded. Choose $\zeta<\eta/2$. The preceding level series converge at the endpoints and in the weighted sums by the exponential slack. Thus \eqref{eq:local} applies and forces $\sup_i A_i<\infty$. By \eqref{eq:layernorm} this gives \(\|w\|_{p,\infty}<\infty\). Applying \(f=R^*w\) yields \(\|f\|_{p,\infty}\le C_p\|h\|_{p',\infty}^{1/(p-1)}\), completing the proof.
\end{proof}

\section{Linear dependence in Lorentz power perturbations}\label{sec:power}
\begin{theorem}\label{thm:power}
Let $U$ be a compatible linear operator bounded on $L^{u_-}$ and $L^{u_+}$ of scalar or Euclidean-vector fields, with $1<u_-<p<u_+<\infty$. Suppose $w\in L^{p,q}$ and $Uw=0$ in the natural sum space. For every $0<q\le\infty$ and sufficiently small real $\varepsilon$,
\[
 \|U(|w|^\varepsilon w)\|_{p/(1+\varepsilon),\,q/(1+\varepsilon)}
 \le C|\varepsilon|\|w\|_{p,q}^{1+\varepsilon}.
\]
The power field is defined to be zero wherever \(w=0\). We take \(|\varepsilon|\) sufficiently small that \(1+\varepsilon>0\) and the shifted primary exponent remains between the strong endpoints. The constant is uniform in $\varepsilon$. For fixed $q$ it and the smallness threshold can be chosen uniformly in compact subintervals of $(u_-,u_+)$ for $p$.
\end{theorem}
\begin{proof}
The zero perturbation is immediate from $Uw=0$. For nonzero $\varepsilon$ use the amplitude layers $E_i$ of $w$ with $A_i=\int_{E_i}|w|^p$ as above. To estimate the output distribution at height $|\varepsilon|2^{(1+\varepsilon)k}$ subtract $2^{\varepsilon k}Uw=0$. On layer $i$, the mean value theorem for the exponential gives
\[
 |(|w|^\varepsilon-2^{\varepsilon k})w_i|
 \le C|\varepsilon|(1+|i-k|)2^{\varepsilon k+|\varepsilon||i-k|}|w_i|,
\]
because $\log_2|w|$ lies between $i$ and $i+1$, and the worst intermediate exponential is at most a fixed factor times $2^{\varepsilon k+|\varepsilon||i-k|}$. Distribute the total threshold over layers with weights $c_\sigma 2^{-\sigma|i-k|}$ summing to one, where $\sigma>0$ is fixed small. If every individual output is bounded by its allocated threshold, their sum is bounded by the total threshold. The individual contributions form a convergent series in the sum of adjacent strong spaces: use the $u_+$ norm for $i\le k$, and $u_-$ for $i>k$. As the $A_i$ are bounded for $w$ in weak $L^p$, the obtained geometric decay below (with $\sigma$ omitted) gives absolute tail convergence in each strong space and hence an almost everywhere convergent subsequence of partial sums. The union estimate for distribution functions is therefore valid also in the limit.

Chebyshev's inequality for the individual contributions, using $u=u_+$ for $i\le k$ and $u=u_-$ otherwise, gives
\begin{align*}
 2^{pk}&|\{|U(|w|^\varepsilon w)|>|\varepsilon|2^{(1+\varepsilon)k}\}|\\
 &\le C\sum_i(1+|i-k|)^u
   2^{(i-k)(u-p)+u(\sigma+|\varepsilon|)|i-k|}A_i
 \le C\sum_i 2^{-c_*|i-k|} A_i .
\end{align*}
For the first inequality, use $\|w_i\|_u^u\le C2^{i(u-p)}A_i$ and divide the power of the bound by the allocated threshold power. The factors $|\varepsilon|^u$ cancel, the factor $2^{\varepsilon ku}$ cancels, and multiplication by $2^{pk}$ leaves precisely the powers displayed. For the last inequality, the unperturbed exponent of $2^{|i-k|}$ is strictly negative: it is $-(u_+-p)$ or $-(p-u_-)$, respectively. Choose $\sigma$ and then the perturbation range small enough that $u(\sigma+|\varepsilon|)$ is less than half the corresponding gap for both exponents. The polynomial factor can be absorbed into a strictly smaller exponential; all constants can be uniform on the indicated compact $p$-ranges.

The left side is the normalized distribution sequence for $|\varepsilon|^{-1}U(|w|^\varepsilon w)$ at base $2^{1+\varepsilon}$ and exponent $p/(1+\varepsilon)$, since the power of the threshold is $2^{pk}$. Take the $\ell^{q/p}$ quasi-norm and use the geometric convolution bound. By the distribution formula of Section~2, the left quasi-norm is comparable to the Lorentz norm of that output to power $p/(1+\varepsilon)$, and the right is comparable to $\|w\|_{p,q}^p$. Raising both sides to the power $(1+\varepsilon)/p$ and restoring $|\varepsilon|$ proves the theorem. The base and exponents run over compact positive intervals as $\varepsilon\to0$, so the discretization constants stay uniform (the supremum case uses the same monotonicity).
\end{proof}

\begin{corollary}[Curl-free Lorentz power stability]
Let \(n\ge2\), \(1\le a,b\le n\), \(a\ne b\), and \(w=\nabla\varphi\in L^{p,q}(\mathbb R^n;\mathbb R^n)\), where \(\varphi\) is a tempered distribution. Then
\[
 \|R_a(|w|^\varepsilon w_b)-R_b(|w|^\varepsilon w_a)\|_{p/(1+\varepsilon),\,q/(1+\varepsilon)}
 \le C|\varepsilon|\|w\|_{p,q}^{1+\varepsilon}
\]
under the parameter conditions of Theorem~\ref{thm:power}, with constants independent of dimension for each pair of components.
\end{corollary}
\begin{proof}
Take \(U(w)=R_aw_b-R_bw_a\). It is bounded on the adjacent strong spaces by the dimension-free Riesz estimates. Since distributional derivatives commute, the multiplier identity gives \(Uw=0\) away from frequency zero; a distribution supported at frequency zero is a finite sum of derivatives of the Dirac mass, so the residual in physical space is a polynomial. A nonzero polynomial has infinite measure level set \(\{|P|>\lambda\}\) for sufficiently small \(\lambda>0\): for a nonconstant polynomial its leading homogeneous term is separated from zero on an open cone of directions, where the polynomial grows uniformly beyond a sufficiently large radius; for a constant the statement holds on all of \(\mathbb R^n\). On the other hand, for \(g=g_-+g_+\in L^{u_-}+L^{u_+}\), Chebyshev gives
\[
 |\{|g|>\lambda\}|\le(2/\lambda)^{u_-}\|g_-\|_{u_-}^{u_-}
             +(2/\lambda)^{u_+}\|g_+\|_{u_+}^{u_+}<\infty.
\]
Thus the polynomial vanishes, and Theorem~\ref{thm:power} applies. This is the whole-space component estimate related to the question following \cite[Theorem~2.5]{MS}.
\end{proof}

\section*{Declaration of AI assistance}
OpenAI's ChatGPT was used extensively in the mathematical exploration, development of proofs, computational checks, literature review, and preparation of this manuscript. The authors directed the research and selected the results presented in this work. The authors take full responsibility for the mathematical claims and the final manuscript.

\end{document}